\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs,bm}
\usepackage{enumitem,microtype}
\usepackage[hmargin=1.04in,vmargin=0.98in,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{163E58}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={From point connectivities to cluster measures in the planar random-cluster model},pdfauthor={Yan Ru Pei},pdfkeywords={random-cluster model, cluster measures, moment problem, isoradial graphs}}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\M}{\mathcal M}
\newcommand{\Spos}{\mathcal S}
\newcommand{\one}{\mathbf 1}

\newcommand{\dd}{\mathrm d}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\supp}{supp}
\title{\bfseries From point connectivities to cluster measures\\in the planar random-cluster model}
\author{Yan Ru Pei\\[2pt]\small\texttt{yanrpei@gmail.com}}
\date{December 16, 2026}
\begin{document}
\maketitle

\begin{abstract}
Suppose we know the probabilities that specified groups of marked points
lie in common clusters, allowing different groups to share a cluster.
What do these data tell us about the random collection of cluster masses?
We prove a reconstruction theorem for countable families of measures on
a compact space. Integrated connection data with at least two marks per
group determine the limiting law of the family weighted by squared mass,
under a factorial bound on the moments of the sum of squared masses.
The law detects any loss of quadratic mass into vanishing clusters.
For planar random-cluster models with \(1\le q<4\), we prove universality of
the measured collections on fixed bi-periodic isoradial graphs.
We compare disk events before normalizing each marked vertex.
The resulting point limits and arm bounds transfer the joint cluster measures in finitely many windows
from the square lattice to a fixed bi-periodic isoradial graph. Only the
reference lattice needs a separate bound on the number of large clusters.
\end{abstract}

\section{What the point data record}

Consider two disjoint windows \(A\) and \(B\) in a plane filled with
random clusters. Write \(a_i\) and \(b_i\) for the masses contributed
by cluster \(i\) in the two windows. A connection between one mark in
each window measures, after integration, the expectation of
\(\sum_i a_i b_i\). Now take two pairs of marks, each pair spanning
the windows. Requiring both connections gives the expectation of
\[
  \left(\sum_i a_i b_i\right)^2
  =\sum_i a_i^2 b_i^2+\sum_{i\ne j}a_i b_i a_j b_j .
\]
The first term is present because the two pairs may use the same cluster.
This convention is useful. It gives polynomial moments directly, even
when no formula for the probability of an exact partition is available.

Our aim is to recover the entire collection of measures in the windows,
with the correspondence between windows intact. Two collections with
the same marginal lists of masses may pair those masses differently.
We therefore take the union of the windows as a single observation space.
A cluster gives one measure on that space, however many windows it meets.

There are two obstacles. The sum of the masses may diverge, and a moment
of order \(j\) of a high-degree observable may grow too fast for a
direct moment argument. We weight each cluster by the square of its mass.
This supplies two marks in every group. The total weight \(Q\) then serves
a second purpose. Determinacy for a single scalar variable allows us to
restrict all the other observables to \(Q\le L\), where a compact moment
problem suffices.

\paragraph{Context.}
Camia, Conijn and Kiss~\cite{CCK} constructed scaling limits of clusters
and their counting measures under geometric assumptions, with applications
to triangular site percolation and FK--Ising. Our question concerns the
information contained in integrated point probabilities. It is related
to moment problems for random discrete measures~\cite{KKL}. The scalar
step below uses the square-root exponential criterion associated with
Hardy~\cite{SL}. We include the argument for signed measures because
it is needed with polynomial weights.

For the lattice application, large-scale geometry on isoradial graphs
has been studied in~\cite{DLM,HM}, and square-lattice interface and loop
limits in~\cite{OAI}. For related point and field questions in the
three-state case see~\cite{Pei}. We specify the point and arm inputs
separately in Section~\ref{sec:lattice}. Convergence of unmarked loops
alone would leave the normalization of a marked vertex to be justified.

\section{Reconstruction on a compact space}\label{sec:recon}

Let \(K\) be a compact metric space. Denote by \(\Spos=\M_+(K)\) the
space of finite positive Borel measures on \(K\), including \(0\).
Write \(\mu(f)=\int f\,\dd\mu\) and \(m(\mu)=\mu(1)\). Use the topology
of weak convergence against bounded continuous functions on both
\(\Spos\) and \(\M_+(\Spos)\). Both spaces are Polish. The sets
\(B_R=\{\mu:m(\mu)\le R\}\) are compact.

For a random finite or countable family of nonzero measures
\((\mu_i)_i\) in \(\Spos\), with repetitions allowed, put
\begin{equation}\label{eq:M}
  m_i=m(\mu_i),\qquad Q=\sum_i m_i^2,\qquad
  M=\sum_i m_i^2\,\delta_{\mu_i}.
\end{equation}
We require \(Q<\infty\) almost surely. For a partition \(\pi\) of
\(\{1,\ldots,p\}\) with all blocks of size at least two and
\(f_1,\ldots,f_p\in C(K,\R)\), call
\begin{equation}\label{eq:data}
 I_\pi(f_1,\ldots,f_p)
  =\E\prod_{b\in\pi}
       \left(\sum_i\prod_{a\in b}\mu_i(f_a)\right)
\end{equation}
an \emph{inclusive moment}. The indices in different sums are unrestricted.
Each sum converges absolutely since
\(\sum_i m_i^k\le Q^{k/2}\) for \(k\ge2\).

\begin{theorem}[Reconstruction]\label{thm:abstract}
Let \(M_n,Q_n\) arise from families as in~\eqref{eq:M}. Suppose that every
inclusive moment~\eqref{eq:data} converges to a finite limit and that,
for a constant \(C>0\) independent of \(j\),
\begin{equation}\label{eq:growth}
 \limsup_{n\to\infty}\E Q_n^j\le C^{2j}(2j)!
 \qquad(j=1,2,\ldots).
\end{equation}
Then \((M_n,Q_n)\) converges in law to \((M,M(1))\). The limiting
inclusive moments uniquely determine this law. Almost surely
\begin{equation}\label{eq:defect}
 M=D\delta_0+\sum_i m(\nu_i)^2\,\delta_{\nu_i},
 \qquad D\ge0,\qquad \nu_i\in\Spos\setminus\{0\}.
\end{equation}
Off zero the associated counting measures converge vaguely in law,
jointly with \((M_n,Q_n)\). The collection in~\eqref{eq:defect} is
unordered and retains multiplicities.
\end{theorem}

\begin{proof}
\emph{Tightness and representation.}
For \(L>0\) set
\[
 \mathcal K_L=\{\lambda\in\M_+(\Spos):
     \lambda(1)\le L,\ \supp\lambda\subset B_{\sqrt L}\}.
\]
This set is compact. Since \(M_n\in\mathcal K_L\) on \(Q_n\le L\),
the first moment bound gives tightness. Along any convergent subsequence
we may realize the convergence almost surely by the Skorokhod
representation theorem. Total masses converge, hence \(Q_n\to Q=M(1)\)
on this realization. For every \(r>\sqrt Q\), eventually \(M_n\) gives
zero mass to the open set \(\{m>r\}\). The open-set inequality gives
\(\supp M\subset B_{\sqrt Q}\).

On \(\Spos\setminus\{0\}\) divide by \(m^2\). For any continuous test
with compact support there, division gives a continuous function
extending by zero at \(0\). Thus \(m^{-2}M_n\) converges vaguely to
\(m^{-2}M\) off zero. Locally finite counting measures are vaguely
closed on this locally compact space. Indeed one can exhaust it by
compact mass bands with boundary of limit measure zero. On each band
the numbers of atoms converge and are eventually constant, and compactness
gives a limiting list of that length. This proves~\eqref{eq:defect},
including possible multiplicities.

\emph{Identification of polynomial moments.}
For \(h(\mu)=\prod_{\ell=1}^k\mu(g_\ell)\), \(g_\ell\in C(K,\R)\),
allowing the empty product, we have
\begin{equation}\label{eq:marks}
 M_n(h)=\sum_i\mu_{n,i}(1)^2\prod_{\ell=1}^k\mu_{n,i}(g_\ell).
\end{equation}
One block with two extra constant tests gives this sum. Thus for every
product \(F(\lambda)=\prod_{s=1}^r\lambda(h_s)\), including \(F=1\),
all the numbers \(\E[F(M_n)Q_n^j]\), \(j\ge0\), are known, since \(\E 1=1\).

These identities pass to the subsequential limit. On the realization
above all supports along a converging sequence lie in a common mass
ball, so cutting off \(h\) continuously outside a larger ball proves
\(M_n(h)\to M(h)\). Moreover,
\[
 |M_n(h)|\le Q_n^{1+k/2}\prod_{\ell=1}^k\|g_\ell\|_\infty .
\]
For each fixed product and power, a higher integer moment in
\eqref{eq:growth} gives uniform integrability along the tail of the
sequence. The limiting moments therefore give \(\E[F(M)Q^j]\), and
\(Q\) satisfies the bound in~\eqref{eq:growth}.

\emph{Restriction to a bounded total weight.}
Define a finite signed measure on \([0,\infty)\) by
\[
 \sigma_F(H)=\E\big[F(M)\one_{\{Q\in H\}}\big].
\]
We know all of its moments. For \(0<t<C^{-1}\),
\[
 \E\cosh(t\sqrt Q)
   =\sum_{j\ge0}\frac{t^{2j}\E Q^j}{(2j)!}
   \le (1-C^2t^2)^{-1}.
\]
Since \(|F(M)|\) is bounded by a polynomial in \(1+Q\), at a smaller
positive \(s\) we obtain \(\int e^{s\sqrt x}\,\dd|\sigma_F|(x)<\infty\).
Average the images of \(\sigma_F\) under \(x\mapsto\sqrt x\) and
\(x\mapsto-\sqrt x\). The resulting signed measure has known even
moments and vanishing odd moments. Its bilateral Laplace transform is
analytic on \(\{z:|\Re z|<s\}\), where the derivatives at zero determine
it by analytic continuation. Uniqueness of the Fourier transform now
determines the symmetrized measure. Squaring gives back \(\sigma_F\).
In particular \(\E[F(M)\one_{\{Q\le L\}}]\) is determined for every
\(L\), even at an atom of the distribution of \(Q\).

\emph{Uniqueness.}
On \(B_{\sqrt L}\) the algebra spanned by the monomials \(h\) contains
constants and separates points. By Stone--Weierstrass it is dense in
the real continuous functions. Consequently the maps
\(\lambda\mapsto\lambda(h)\) separate measures in \(\mathcal K_L\)
and are continuous there. A second application of Stone--Weierstrass
shows that the products \(F\) and their linear combinations determine
the restricted law on \(\mathcal K_L\). Letting \(L\) increase proves
uniqueness of the full law. Every converging subsequence has this law,
which proves convergence of the sequence.
\end{proof}

\begin{corollary}[Transfer of the small-mass bound]\label{cor:transfer}
Suppose two sequences satisfy Theorem~\ref{thm:abstract} with the same
limiting inclusive moments. If the first limit has \(D=0\) almost surely,
then both sequences satisfy
\begin{equation}\label{eq:tail}
 \lim_{u\downarrow0}\limsup_{n\to\infty}
 \E\sum_{i:m_{n,i}\le u}m_{n,i}^2=0.
\end{equation}
\end{corollary}
\begin{proof}
The law of \(M\) is common. On a representation with almost sure
convergence, the closed-set inequality bounds the upper limit of
\(M_n\{m\le u\}\) by \(M\{m\le u\}\). Truncation at a fixed total
weight and uniform integrability of \(Q_n\) give the same inequality
in expectation. The right side decreases in expectation to \(\E D=0\).
\end{proof}

\begin{remark}
The zero atom is necessary. At a single \(x\in K\) take \(n\) copies
of \(n^{-1/2}\delta_x\). Each block of size \(k\) contributes
\(n^{1-k/2}\) for constant tests. The counting measures converge vaguely
to the empty collection off zero, yet \(Q_n=1\) and \(M_n\to\delta_0\).
The pair data distinguish this limit from an empty family.
\end{remark}

\section{Universality on periodic isoradial graphs}\label{sec:lattice}

Fix \(1\le q<4\). Consider the full-plane critical FK model on the
square lattice and on a fixed bi-periodic isoradial graph with canonical
critical weights. Write \(\phi_\delta\) for either law, suppressing the
graph. The parameter \(\delta\) is the actual spacing on the square
lattice and the circumradius on the isoradial graph. Each graph is
obtained by scaling a fixed embedded graph with finitely many vertex
orbits. All edge lengths are \(O(\delta)\).

Let \(K=\bigcup_{l=1}^s K_l\), where the \(K_l\) are compact planar
windows with pairwise positive separation and boundaries of Lebesgue
area zero. Choose a periodic measurable partition of the plane up to
area-null sets, with one cell \(V_v\) per vertex \(v\). Require
\(v\in V_v\), area-null cell boundaries, \(\diam V_v\le D_0\delta\)
and \(|V_v|\asymp\delta^2\), uniformly in \(v\) and \(\delta\).
Voronoi cells give one choice. The covering requirement ensures the
correct area factor even when the vertex orbits have different densities.

Use Euclidean disks and write
\[
 a_\delta(v,u)=\phi_\delta(v\longleftrightarrow B(v,u)^c),
 \qquad a_\delta(v)=a_\delta(v,1).
\]
For each full-plane cluster \(C\) meeting \(K\) in vertices, define
\begin{equation}\label{eq:cluster}
 \mu_{\delta,C}=\sum_{v\in C\cap K}
             \frac{|V_v|}{a_\delta(v)}\,\delta_v .
\end{equation}
Paths may leave \(K\). The denominator uses the arm probability of
the individual vertex. Apply~\eqref{eq:M} to this family to obtain
\(M_\delta,Q_\delta\).

\subsection{Point estimates and statement}

For a partition \(\pi\) as in~\eqref{eq:data}, let \(E_\pi(\mathbf v)\)
mean that for each block all its vertices belong to one cluster.
That cluster can also serve other blocks. We establish four properties below.

\begin{enumerate}[label=\textup{(H\arabic*)},leftmargin=3.3em,ref=H\arabic*]
\item\label{h:points} \emph{Separated connectivities.}
For every such \(\pi\), every tuple of distinct planar points
\(\mathbf x=(x_1,\ldots,x_p)\) and every choice \(v_i^\delta\to x_i\),
\begin{equation}\label{eq:points}
 \frac{\phi_\delta(E_\pi(\mathbf v^\delta))}
      {\prod_{i=1}^p a_\delta(v_i^\delta)}
 \longrightarrow P_\pi(\mathbf x)<\infty
\end{equation}
with the same functions on the two graphs.

\item\label{h:rv} \emph{One-arm scaling.}
In lattice units, on each vertex orbit the function
\(b_v(R)=\phi_1(v\longleftrightarrow B(v,R)^c)\) is positive
and regularly varying with index \(-d\), \(0<d<1\). Thus
\(b_v(tR)/b_v(R)\to t^{-d}\) for each \(t>0\).

\item\label{h:buffer} \emph{Buffered comparison.}
For \(c_0\delta\le u\le1\), the conditional probability of the arm
from \(v\) to \(B(v,u)^c\), given the edges outside \(B(v,Lu)\),
is at most \(c_1 a_\delta(v,u)\) almost surely. Here the exterior
contains all edges with both ends outside the disk. The constants
including \(L\ge2\) are uniform on each fixed graph.

\item\label{h:count} \emph{Large clusters on the square lattice.}
For each \(\epsilon>0\), the number \(N_\delta(\epsilon)\) of
distinct clusters meeting \(K\) and of Euclidean diameter greater
than \(\epsilon\) satisfies
\(\limsup_{\delta\downarrow0}\E N_\delta(\epsilon)<\infty\)
on the square lattice.
\end{enumerate}

\begin{theorem}[Transfer between lattices]\label{thm:plane}
For each fixed graph as above, the laws of
\((M_\delta,Q_\delta)\) converge on both graphs to the same law
\((M,Q)\). Almost surely \(D=0\) in~\eqref{eq:defect}. The positive
cluster measures, counted with multiplicity, converge jointly as
counting measures off zero. Each limiting atom records all its
restrictions to the \(K_l\) together. The limiting data determining
the law are
\begin{equation}\label{eq:integral}
 \int_{K^p} P_\pi(\mathbf x)\prod_{i=1}^p f_i(x_i)\,
             \dd x_1\cdots\dd x_p .
\end{equation}
In particular the law is independent of the choice of admissible cells.
\end{theorem}

The point limits in~\ref{h:points} are needed at each fixed order.
Their growth with the order will follow from local tests. We first
verify the four properties, keeping the two lattice normalizations
separate.

\subsection{Comparing the two lattices}

\paragraph{From oriented loops to disk events.}
For disjoint open disks about the marked points let \(Y_\pi\) be
the event that within each block one primal cluster meets all the
disks. Witnesses for different blocks may coincide.
We use the two-sided oriented loop coupling of
\cite[Theorem~1.1]{HM} in fixed bounded windows. Its error in
curve distance is at most \(h=o(1)\) with probability tending to
one, where we may increase \(h\) so that \(\delta=o(h)\).
The square spacing in this coupling is \(\sqrt2\delta\).
Use the actual spacing of each graph for its own cells.
We show why an additive error for loops suffices here, before
dividing by any small point probabilities.

Use disjoint Jordan representatives of the discrete medial loops
by a smoothing of size \(O(\delta)\). The collar of each loop,
its closed hull with the open interiors of the immediate children
removed, is within \(O(\delta)\) in Hausdorff distance of the
cluster just inside it. Indeed in each rhombus the two interface
arcs connect around the chosen diagonal, leaving every point of
the corresponding region within a cell diameter of its cluster.
Each side of a loop has one adjacent cluster. With the convention
of \cite{HM} the inside is primal for clockwise loops.

Fix a center \(z\), a radius \(s>0\) and a large box \(B_R\).
For each loop \(L\) in the box enclosing \(B_s(z)\) choose a
closest point \(p(L)\) to \(z\) by a deterministic rule. Given
the occurrence of this particular oriented loop, the chance that
some child enclosing \(B_s(z)\) comes within \(5h\) of \(p(L)\)
is at most \(C(h/s)^\eta\) for some \(\eta>0\).
Indeed the type opposite the inner cluster has free boundary
inside the given loop. The routing fixes a connected inner
boundary of the first type, and cuts the edges of the opposite
type crossing that boundary. The spatial Markov property and
boundary comparison dominate the remaining opposite-type edges
by the plane law. A child as above requires an arm of that type
from \(B_{7h}(p(L))\) to distance \(s/2\).
Use the annular crossing bounds of \cite{DLM,P2} for both types.

The expected number of these possible parents is bounded for
fixed \(s,R\), independently of mesh. In fact they form a chain.
Given one specified parent, there is probability at least
\(b(s,R)>0\) that it has no counted child. In the dominating
plane comparison a finite grid of blocking crossings of the
other type in long strips, with mesh less than \(s/4\), excludes
any such child. Use fixed-ratio crossings and positive association,
with the strips extended past the box. Thus the count \(M_*\)
satisfies \(\E M_*\le1+(1-b)\E M_*\) by summing over all
possible parents. This also bounds the probability of any bad
near-contact by \(O_{s,R}((h/s)^\eta)\).

Outside this exceptional event the order of a parent and child
around the disk persists for any two close partners. The point
on \([z,p(L)]\) at distance \(3h\) from \(p(L)\) is inside the
parent and outside the child, at distances at least \(3h,2h\)
from their traces. Both windings persist there and at \(z\).
This proves the claimed order without selecting a bijection of
the loop collections.

Now take a witness cluster with outer loop \(L\) on one graph,
and any partner \(L'\) on the other. For a disk of radius \(r\)
that it meets, if \(L\) comes within \(r+3h\) of its center,
the primal cluster adjacent to \(L'\) meets the disk enlarged by
\(6h\). Otherwise \(L\) encloses the disk. Winding and orientation
give the same inside primal type at \(L'\). If this cluster
missed the disk of radius \(r+10h\), the collar description would
put the disk of radius \(r+8h\) inside a child of \(L'\).
Apply the preceding order test in reverse with \(s=r/2\).
A partner of that child lies inside \(L\) and encloses the original
disk by winding and distance. This contradicts the original hit.
The same adjacent primal cluster thus works for every disk in
the block. Apply the argument simultaneously to the finitely many
disks in both directions. Witnesses whose outer loop escapes the
large box cost a vanishing error as \(R\to\infty\), by the arm
bound from the fixed observation region.

The square disk probabilities and their continuity in the radii
are given in \cite[Section~3, (5) and Theorem~3.1]{Pei}.
Sandwiching between slightly contracted and expanded disks gives
their common limits \(Y_\pi(r;\mathbf x)\) for equal radii \(r\).
The same comparison works for finite unions of disk tests on the
same configuration. In particular write
\[
 A_\delta(v;r,\lambda)=
 \phi_\delta(B_r(v)\longleftrightarrow B_\lambda(v)^c).
\]
Cover the circle of radius \(\lambda\) by finitely many disks
of radius \(\epsilon\) whose half-disks still cover it.
A path reaching beyond the circle hits one for small mesh.
Use the union of these tests for the upper bound, and start
on the comparison graph with radii \(r-\epsilon,\lambda+3\epsilon\)
for the lower bound. Let mesh go to zero, then the box increase,
then \(\epsilon\downarrow0\). This gives the common arm limit
\(p_*(r/\lambda)\) at continuity radii. It suffices to take \(r\)
through such radii. The square law gives
\(p_*(sr)/p_*(r)\to s^d\) with
\(d=(8-\kappa)(3\kappa-8)/(32\kappa)\),
\(\kappa=4\pi/\arccos(-\sqrt q/2)\), by \cite[Sections~3--4]{Pei}.

\paragraph{Returning to individual vertices.}
Take \(4d_0\) below the minimum separation and choose
\(0<d_0\le\min(1,\lambda/4)\). For \(t=(r/d_0)^{1/3}\)
small, the lattice factorization of \cite[Lemma~3.3]{Pn}
holds for \(1\le q\le4\). With the local factors \(\theta_i\)
of that lemma it gives
\[
 \phi_\delta(E_\pi)=(1+O_p(t^\eta))
                     \phi_\delta(Y_\pi)\prod_i\theta_i .
\]
The same local factor calibrates an arm to a fixed radius,
\[
 a_\delta(v_i,\lambda)=(1+O(t^\eta))\theta_i
                                     A_\delta(v_i;r,\lambda).
\]
For the latter identity use \cite[Proposition~3.5(iii)]{P2}
with the constant target outside \(B_\lambda(v_i)\), the starting
set \(B_r(v_i)\) and the local event that \(v_i\) reaches the
boundary of the square of radius \(t^2d_0\). The comparison
scale is \(td_0\). If both connections occur without joining,
there is no open circuit surrounding the small disk inside the
square. This decreasing event has probability \(O(t^\eta)\)
even after conditioning on the two increasing events, by positive
association and the annular bound. Take the mesh sufficiently small
at each fixed \(r\).

Dividing with \(\lambda=1\) cancels the local factors. First
take the mesh limit in the disk ratios at fixed \(r\), then
let \(r\downarrow0\). Both graphs are squeezed within relative
\(O_p(t^\eta)\) of \(Y_\pi(r;\mathbf x)/p_*(r)^p\), where \(p\) is the number of marks.
This proves~\ref{h:points} by the square point theorem.
Dividing the two single-arm formulas gives
\(a_\delta(v,\lambda)/a_\delta(v,1)\to\lambda^{-d}\)
for every orbit, proving~\ref{h:rv}.

\paragraph{The remaining bounds.}
For~\ref{h:buffer} choose a fixed sufficiently large \(L\).
Place the arm test in a full square containing its first exit
edge, and a larger full square within \(B(v,Lu)\).
The ratio comparison for boundary wirings in
\cite[Proposition~3.3]{P2}, followed by averaging, gives the
claim. Choose \(c_0\) to accommodate the bottom lattice scale.
For~\ref{h:count} cover \(K\) by finitely many disks of radius
\(\epsilon/8\). A cluster of diameter greater than \(\epsilon\)
meeting such a disk reaches past radius \(\epsilon/4\).
Explore the physical clusters touching the inner boundary of
this annulus, completing each and revealing its incident closed
edges. The residual law is dominated for crossings by restoring
the deleted edges and wiring the original boundary. Even for
this wiring an interior dual circuit has probability bounded
below by a positive constant, by the buffered crossing bound.
Thus after each crossing the probability of one more is at most
\(1-c\). The geometric tail gives the required expectation.

\subsection{An integrable bound at every order}

Fix \(d<\alpha<1\). For either graph we have, with a constant \(c\),
\begin{equation}\label{eq:ratio}
 \frac{a_\delta(v,u)}{a_\delta(v)}\le c u^{-\alpha}
 \quad(\delta\le u\le1),\qquad
 a_\delta(v)^{-1}\le c\delta^{-\alpha}.
\end{equation}
Indeed, by \ref{h:rv}, \(b_v(R)/b_v(2R)\le 2^\alpha\)
for large \(R\), uniformly over the finitely many orbits.
Iterate over dyadic scales from \(u/\delta\) to \(1/\delta\)
and use monotonicity for the last step. Scales below the fixed
threshold cost a bounded factor, which also gives the second inequality.

For \(p\ge2\), set
\[
 r_i(\mathbf x)=\min\bigl(1,\min_{j\ne i}|x_i-x_j|\bigr).
\]
For cell variables \(x_i\in V_{v_i}\), use the convention
\(0^{-\alpha}=\infty\).

\begin{lemma}\label{lem:bound}
For a bounded box \(U\) containing all cells of vertices in \(K\)
at sufficiently small mesh, there are constants \(A,B\) independent
of \(p,\pi,\delta\) such that
\begin{align}
 \frac{\phi_\delta(E_\pi(\mathbf v))}{\prod_i a_\delta(v_i)}
    &\le A^p\prod_i r_i(\mathbf x)^{-\alpha}, \label{eq:env}\\
 \int_{U^p}\prod_i r_i(\mathbf x)^{-\alpha}\,\dd\mathbf x
    &\le B^p p! . \label{eq:fac}
\end{align}
\end{lemma}

\begin{proof}
Put \(\rho_i=r_i(\mathbf v)\). Test an arm at \(v_i\) to radius
\(u_i=\rho_i/(4L)\) when \(\rho_i>c_2\delta\), choosing \(c_2\) large
enough for~\ref{h:buffer} and the edge-length bound. Each tested
vertex must connect to another vertex in its block at distance at
least \(\rho_i\). This uses the absence of singleton blocks.
The arm tests are measurable up to the first edge leaving their
respective disks. The buffered disks are disjoint, and each other
test is measurable in the exterior of any one buffer. Conditioning
successively bounds the probability by the product of
\(c_1a_\delta(v_i,u_i)\) over tested indices.

After division, each tested factor costs at most \(c\rho_i^{-\alpha}\)
by~\eqref{eq:ratio}. Every untested factor costs at most
\(c\delta^{-\alpha}\), including repeated vertices. Since
\(r_i(\mathbf x)\le\rho_i+2D_0\delta\), these estimates yield
\eqref{eq:env}.

For~\eqref{eq:fac}, use
\[
 r_i(\mathbf x)^{-\alpha}
 \le 1+\sum_{j\ne i}|x_i-x_j|^{-\alpha}.
\]
Expansion gives at most \(p^p\) directed graphs. Vertex \(i\)
has no outgoing edge if it contributes \(1\), and otherwise has
one edge to its chosen \(j\). Integrate vertices with no incoming
edges successively. Each costs a bounded factor by the uniform
\(L^1(U)\) bound on the kernel sections. Only disjoint cycles can
remain. Integrating one vertex of a cycle costs at most
\[
 \sup_{y\in U}\int_U |x-y|^{-2\alpha}\,\dd x<\infty
\]
by Cauchy--Schwarz, also for a two-cycle. The remaining paths can
be integrated from their ends. Each graph thus costs at most a
constant to the power \(p\), and \(p^p\le e^p p!\).
\end{proof}

\subsection{Proof of the transfer theorem}

\begin{proof}[Proof of Theorem~\ref{thm:plane}]
Expanding the cluster sums gives the exact moment
\begin{equation}\label{eq:sum}
 \sum_{v_1,\ldots,v_p\in K}
 \phi_\delta(E_\pi(\mathbf v))
 \prod_{i=1}^p\frac{|V_{v_i}|f_i(v_i)}{a_\delta(v_i)} ,
\end{equation}
where the sums run over vertices and include coincidences. For each
tuple there is a unique cluster choice for each block on \(E_\pi\).
This is why distinct blocks require no exclusion correction.

Write~\eqref{eq:sum} as an integral on \(U^p\), selecting for each
\(x_i\) its cell vertex \(v_i\) and setting the integrand to zero
if any \(v_i\notin K\). Almost every tuple is distinct and avoids
the window boundaries. At such tuples \(v_i\to x_i\) and the inclusion
indicators converge. By~\ref{h:points} and Lemma~\ref{lem:bound},
dominated convergence gives~\eqref{eq:integral}. Taking \(j\) pairs
and all tests equal to one gives \(\E Q_\delta^j\le(AB)^{2j}(2j)!\).
Theorem~\ref{thm:abstract} now gives a common law along every mesh
sequence.

It remains to exclude \(D>0\). Work on the square lattice. Clusters
of diameter at most \(\epsilon\) contribute only pairs with
\(|v_1-v_2|\le\epsilon\). By~\eqref{eq:env}, for small \(\epsilon,\delta\)
their expected quadratic mass is at most
\[
 A^2\int_{U^2}\one_{\{|x-y|\le\epsilon+2D_0\delta\}}
             |x-y|^{-2\alpha}\,\dd x\,\dd y
 \le c(\epsilon+2D_0\delta)^{2-2\alpha}.
\]
The remaining clusters of mass less than \(u\) contribute at most
\(u^2 N_\delta(\epsilon)\). By the open-set inequality for \(\{m<u\}\)
and Fatou's lemma on a weakly convergent realization,
\[
 \E D\le \E M\{m<u\}
 \le c\epsilon^{2-2\alpha}
       +u^2\limsup_{\delta\downarrow0}\E N_\delta(\epsilon).
\]
Let \(u\downarrow0\) at fixed \(\epsilon\) using~\ref{h:count},
then let \(\epsilon\downarrow0\). This proves the assertion on
both graphs by equality of laws and gives~\eqref{eq:tail} by
Corollary~\ref{cor:transfer}. Finally each window is open and closed
relative to \(K\), so restriction to it is continuous. The tuple
of restrictions of a single atom retains its correspondence across
all the windows.
\end{proof}

\section{Reading the limiting law}

For two windows write \(\nu_i\) for the positive atoms listed with
multiplicity as in~\eqref{eq:defect}. For example,
\[
 \E\sum_i\nu_i(K_1)\nu_i(K_2)
 =\int_{K_1\times K_2}P_{\{\{1,2\}\}}(x,y)\,\dd x\,\dd y .
\]
Indeed the sum inside the expectation is obtained by integrating
\(\mu(K_1)\mu(K_2)/m(\mu)^2\) against \(M\) off zero. The quotient
is bounded and continuous there. A cutoff at small mass can be removed
by~\eqref{eq:tail}. The same argument applies to each block of
\eqref{eq:data}, using higher moments of \(Q\) for products.
For a fixed positive mass threshold the individual atoms above it
can be matched under a convergent realization whenever the limit has
no atom at the threshold. A restriction of zero mass supplies no
observable identification within that window.

If the arm-normalized two-point function has common value \(c_*>0\)
at unit separation, the convention with unit two-point value divides
each \(\mu_{\delta,C}\) by \(\sqrt{c_*}\) and \(Q_\delta\) by \(c_*\).
This is a deterministic change of units after site normalization.

The result concerns weak convergence of measured collections in fixed
windows. It does not recover paths inside clusters, imply total
variation convergence from the mesh, or give uniformity over a
family of changing graphs.

\section*{AI assistance}
AI tools assisted with developing and checking the mathematical
arguments and with drafting and editing the manuscript. The checks
by AI agents were informal.


\begin{thebibliography}{99}
\bibitem{CCK} F. Camia, R. P. Conijn, D. Kiss.
\emph{Conformal measure ensembles for percolation and the FK--Ising model}.
\arxiv{1507.01371v3}.
\bibitem{DLM} H. Duminil-Copin, J.-H. Li, I. Manolescu.
\emph{Universality for the random-cluster model on isoradial graphs}.
\arxiv{1711.02338}.
\bibitem{HM} U. T. Hansen, I. Manolescu.
\emph{Universality of large-scale geometry for critical random-cluster models}.
\arxiv{2611.00425v1}.
\bibitem{KKL} Y. Kondratiev, T. Kuna, E. Lytvynov.
\emph{A moment problem for random discrete measures}.
\arxiv{1310.7872}.
\bibitem{OAI} OpenAI. \emph{Square-lattice FK interfaces and nested loops for \(1\le q<4\)}. \href{https://github.com/openai/math/blob/4eaee87548250b2682affda7d05d947c05554bae/preprints/Square-lattice-FK-interfaces-and-nested-loops-for-1-leq-q-lt-4-September-23-2026/paper.pdf}{OpenAI Math Release, September 23, 2026}, Theorem~1.1(ii).
\bibitem{Pei} Y. R. Pei. \emph{Spin correlations and the magnetization field of the critical three-state Potts model}. Zenodo, 2026. \DOI{10.5281/zenodo.24289951}.
\bibitem{P2} Y. R. Pei. \emph{Orbit-normalized two-point connectivity of the critical four-state random-cluster model on bi-periodic isoradial graphs}. \DOI{10.5281/zenodo.25022810}.
\bibitem{Pn} Y. R. Pei. \emph{Multi-point spin correlations of the critical four-state random-cluster model on bi-periodic isoradial graphs}. \DOI{10.5281/zenodo.25023113}.
\bibitem{SL} J. Stoyanov, G. D. Lin.
\emph{Hardy's condition in the moment problem for probability distributions}.
\DOI{10.1137/S0040585X9798631X}.
\end{thebibliography}
\end{document}